\documentclass[journal,letterpaper]{IEEEtran}
\ifdefined\pdfmapfile\pdfmapfile{+ps2pk35.map}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz,microtype}
\usepackage[hidelinks]{hyperref}
\definecolor{sea}{HTML}{006661}
\definecolor{navy}{HTML}{152D44}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\hypersetup{pdftitle={Can Transmission Expansion Widen a Funding Gap? A Core-Based Price Test},pdfauthor={Justin Candler},pdfsubject={Version 2.3.1}}
\newcommand{\sub}[1]{\subsection{#1}}
\renewcommand{\arraystretch}{1.12}
\begin{document}
\title{Can Transmission Expansion Widen a Funding Gap? A Core-Based Price Test}
\author{Justin Candler\thanks{Justin Candler is with Nous Enterprises LLC. Version 2.3.1, December 16, 2026. The numerical examples use constructed networks and access agreements.}}
\markboth{Transmission planning and cost recovery, version 2.3.1, December 2026}{Candler: Transmission investment and the funding gap}
\maketitle
\begin{abstract}
Can a transmission upgrade lower the cost of serving new customers and still leave more of the investment uncovered? The same upgrade can improve a departing group's alternatives. We derive the largest total bill consistent with every subgroup's standalone offer and separate a funding gap into the saving from disjoint procurement and the shortfall that remains after allowing it. A price test determines when investment falls and the gap grows under both procurement rules. On four modified networks, expansion lowers investment in 14 of 48 reference designs. None of these savings widens the gap. In 11 other designs the gap grows even though the joint cost stays fixed. Over an exploratory range of construction prices, two designs with reserved access exhibit the reversal under both rules at a common price. In one, investment falls by \$10.35 million while the maximum acceptable bill falls by \$18.35 million. For projects with fixed quantities we also bound the deficit under unequal line prices. In a separate test, at least 312 of 640 constructed games remain unfunded under every positive price vector with a spread of at most five to one.

\end{abstract}
\section{Introduction}
\IEEEPARstart{T}{hree} customers ask a utility to serve new loads. The least expensive plan on the existing network requires \$140 million in generation and storage. With a transmission upgrade the same service costs \$129.65 million. A planner preparing to divide the \$10.35 million saving discovers that even the largest bill the customers can jointly accept leaves \$8 million unpaid. This constructed case uses reserved access rights and half the reference transmission price.

The obstacle comes from what each pair of customers could arrange on its own. Two of the pairs could secure service for \$81.65 million each. The remaining pair could do so for \$80 million. For a proposed bill to be acceptable, the charges to each pair must fit its alternative. Adding the three limits counts every customer twice. Together the customers could therefore pay at most $(81.65+81.65+80)/2=121.65$ million. No division of the saving changes that ceiling.

This distinction matters before construction. If an objection concerns one proposed allocation, a different division may resolve it. If every division fails, a planner first needs to verify the separate offers. Does the departing pair retain import capability? Is the same delivery date available? Who must continue to serve existing load? If the offers withstand scrutiny, the remaining choices include revising the service agreement, finding beneficiaries outside the group, or declining the project. The arithmetic alone cannot select among them.

Consider a developer deciding whether to sign a contribution agreement for a shared upgrade. A reduction in reconductoring cost can make a second site viable for a pair of customers, even when it has little effect on the preferred joint plan. A credible alternative must cover the same service obligation, on the same schedule, with an explicit assignment of capacity. A quote available only after an uncertain withdrawal or a later construction season may require a different comparison.

Three questions guide the expansion analysis. How much can the participants collectively pay if any subgroup may procure its own service? How much of a shortfall can be explained by adding disjoint offers together? At what construction prices would a cheaper project increase the funding gap under both ways of procuring service? The first question requires a bill that can actually be issued. The second concerns the compatibility of the offers. The third requires a consistent counterfactual for the original plan as well as the expansion.

The reference experiment finds no instance of the opening reversal among the 14 designs with lower investment. It does find a more frequent mechanism within this sample. An option used by a subgroup alone can make the same joint project harder to finance. We report the reference comparison first and use the price and access sensitivities to explain when the two effects coincide.

A planner may also have a fixed list of upgrades and a range of line estimates. Section~\ref{spreadsection} asks which funding objections survive every price vector in that range. The joint project and each separate alternative keep their own specified quantities in that comparison. This separates uncertainty in the price of a given scope of work from the option to choose a different project.

\sub{Related work}
A marginal-contribution rule such as the Shapley value [1] assigns a bill. Balancedness [2] asks whether any bill can withstand objections by groups of participants. The outside contribution required to stabilize an expense-sharing game is a studied object [3]. Chen and Chen [4] examine conditions for stable capacity investment among stores served by a common facility. The distinction between a particular rule and the existence of some acceptable rule carries directly into transmission planning.

Erli et al. [5] apply the core and nucleolus to allocation of transmission costs for congestion relief. Shu and Mays [6] study a different difficulty. Parties may disagree about the future benefits of an asset whose costs must be allocated in advance. Here all parties can agree on costs and still face an uncovered balance. We allow the same investment opportunity to alter several competing offers, preserving the difference between what a customer gains from the project and what that customer would pay to obtain service elsewhere.

Contreras and Wu [7] examine coalition formation in expansion planning. Kristiansen et al. [8] consider how cooperating countries can divide interconnection benefits and costs. Hogan [9] explains the importance of identifying transmission beneficiaries, and Mays [10] analyzes how interconnection and network expansion interact. Our question arises even after the participants have been identified. Can they pay for the least-cost feasible plan when a change in construction price also alters the terms on which each subgroup could leave?

The timing of corrective decisions affects which service promises are feasible [11]. We require a dispatch that survives each circuit loss with unchanged injections. We hold that service obligation fixed while optimizing the joint plan and every outside offer at the same construction price. The contribution is a comparison of the resulting funding gaps across prices and access rights, including a test of whether the result persists when disjoint offers can be combined. Balancedness, minimum subsidies and affine inequalities supply the underlying methods.

\section{Joint investment and separate offers}

Let $N$ be a finite set of at least two customers and let $\varnothing\ne S\subseteq N$. The expansion experiment uses $N=\{1,2,3\}$. Each subgroup may choose a plan from a finite nonempty set $P_S$ of service-feasible investments. At price multiplier $t\ge0$, define
\begin{equation}
 C_S(t)=\min_{p\in P_S}\{a_p+b_p t\}.
\end{equation}
The intercept includes resources, storage and dedicated service. The slope is the base transmission price. Both are nonnegative. Feasibility is independent of $t$. Each group has at least one no-work option. Write $G=C_N(t)$. A superscript $0$ restricts every group to the fixed network. Setting $t=0$ instead makes construction free while keeping the expanded menu available. Thus $G\le G^0$ and $C_S(t)\le C^0_S$ for every subgroup.

An offer describes the incremental capital cost of a credible departure before customers commit to the joint plan. Existing load remains protected. In a calculation for group $S$, the other applicants have no new load on the system. We assume transferable money within $S$, identical service quality, and a coordinated departure whenever the group can save strictly. A tie permits the proposed bill. There is no strategic bargaining model.

A single bill must survive every challenge. To disprove it one group need only present one cheaper option. This logic does not require several groups to leave at once. It does require that each claimed alternative be individually obtainable at the decision date. If residual service obligations or priority rules depend on who else stays, an analyst must specify the response to each departure. We use the standalone convention throughout. If the cost for $S$ depends on how outsiders organize, a partition function $C(S,\pi)$ can record the different prices of the same group in different partitions $\pi$ [12]. The departure rule must then specify which response is credible. The calculations below hold the outside response fixed.

For real bills $x_i$ in the same units as investment, write $x(S)=\sum_{i\in S}x_i$. Choose a bill domain $D=\mathbb R^N$ if credits are permitted, or $D=\mathbb R_+^N$ if they are forbidden. Suppress $t$ and the fixed domain in the notation. Define the collectible ceiling
\begin{equation}
 B=\max\{x(N)\mid x\in D,\ x(S)\le C_S
        \text{ for all }\varnothing\ne S\subsetneq N\}.
 \label{cap}
\end{equation}
The ceiling is a bound imposed by outside offers. It need not equal the revenue a utility is authorized to collect. For a group with budget $G$ the most it can recover is $\min\{G,B\}$. Write $(y)_+=\max\{y,0\}$. The minimum outside contribution needed for the project is $\Delta=(G-B)_+$, assuming that outside funding leaves all subgroup offers unchanged.

\begin{lemma}[Attainment]\label{attain}
With finite nonnegative costs for all proper nonempty groups, the maximum in (\ref{cap}) exists in either domain. Every total between zero and $B$ is achievable.
\end{lemma}
\begin{proof}
Zero bills are feasible. Each $x_i$ is bounded above by $C_{\{i\}}$. We may restrict attention to bills with $x(N)\ge0$ without reducing the supremum. Then even a signed bill satisfies
\[
 x_i\ge-\sum_{j\ne i} C_{\{j\}}.
\]
The restricted feasible set is closed and bounded in finite-dimensional real space. The linear objective attains its maximum there. Scaling an attaining vector by any factor in $[0,1]$ preserves all inequalities and both sign conventions, giving every intermediate total.
\end{proof}

Consequently a bill covering $G$ exists exactly when $G\le B$. Such a bill belongs to the cost core, with the additional sign restriction when imposed. When $G>B$, the difference measures how much the service terms or the financing arrangement must change before full recovery is possible. It identifies no party obliged to cover that amount.

\sub{Three customers}

First allow signed bills. Denote the singleton costs by $a,b,c$ and pair costs in order $12,13,23$ by $u,v,w$. For a proposed total $g$, the bills must lie in
\[
 [g-w,a],\quad [g-v,b],\quad [g-u,c].
\]
These intervals must be nonempty and their lower and upper sums must straddle $g$. Sufficiency follows by assigning the lower endpoints and distributing the remainder up to each upper endpoint. Consequently,
\begin{align}
 B=\min\{&a+b+c,\ a+w,\ b+v,\nonumber\\
          &c+u,\ (u+v+w)/2\}. \label{five}
\end{align}
The final bound adds the three pair inequalities and divides by two. Every customer belongs to two pairs. Three pair limits of 8 and singleton limits of 6 therefore permit a total of 12, attained by three bills of 4, even though the singleton limits sum to 18.

For nonnegative bills replace the three lower endpoints by their positive parts. Expanding the resulting sum as the maximum over all subsets of the three endpoints gives three further upper bounds on $g$. Thus, writing $B_{\rm s}$ for (\ref{five}),
\[
 B_{\rm n}=\min\{B_{\rm s},u+v,u+w,v+w\}.
\]
The distinction can matter. With $(a,b,c)=(1,1,0)$ and $(u,v,w)=(2,0,0)$, bills $(1,1,-1)$ recover 1. Forbidding the credit forces every bill to zero because pairs 13 and 23 each have a zero ceiling. This example isolates the payment rule. In the numerical designs we report the result of testing both domains.

\sub{What the shortfall measures}
Write $P=\min\{a+b+c,a+w,b+v,c+u\}$ for the cheapest quoted disjoint partition and $H=(u+v+w)/2$ for the overlapping pair bound. For three customers with signed bills, $B=\min(P,H)$ and
\begin{equation}
 \Delta=(G-P)_+ + \big(\min(G,P)-H\big)_+ .\label{split}
\end{equation}
The first term measures the apparent saving from splitting the customers. The second measures what is still uncovered even after granting this saving. The distinction is useful because two separate offers may each rely on the same spare megawatt. We test a hypothetical right to combine disjoint offers. The calculation gives no assurance that a simultaneous dispatch exists.

\begin{proposition}[Disjoint offers]\label{pool}
For any finite $N$ with at least two customers and finite nonnegative quotes, let $P$ be the minimum sum of quotes over partitions of $N$ into at least two nonempty blocks. For every nonempty $S$ replace $C_S$ by
\[
 \bar C_S=\min_{\pi\text{ partition of } S}
                 \sum_{T\in\pi}C_T ,
\]
including the one-block partition. For signed or nonnegative bills the proper-group constraints define the same feasible set as before. The new joint cost is $X=\min(G,P)$ and
\[
 \Delta=(G-P)_++R,\qquad R=(X-B)_+ ,
\]
with $B$ computed in the chosen payment domain. For three customers on signed bills, $R=(X-H)_+$.
\end{proposition}
\begin{proof}
A finite roster has finitely many partitions, and at least two customers permit a split into singletons. Hence all the minima exist. For each proper $S$, summing the original bill constraints over any partition of $S$ gives $x(S)\le\bar C_S$. Conversely $\bar C_S\le C_S$. Hence the payment ceiling is unchanged. Summing over any proper partition of $N$ gives $B\le P$. If $G>P$, then $G-B=(G-P)+(P-B)$. Otherwise $X=G$. For three customers use $B=\min(P,H)$ and $X\le P$ to obtain (\ref{split}).
\end{proof}

This is the cost version of taking a superadditive cover of a payoff game [13]. What matters here is how that familiar operation changes a comparison between investment menus. Put $L=(G-P)_+$. Since $R=\Delta-L$, the change in residual shortfall is
\[
 R-R^0=(\Delta-\Delta^0)+(L^0-L).
\]
Pooling can reduce each shortfall yet increase the measured change if it removes more from the original shortfall. We therefore report both comparisons and their intersection.

\sub{The effect of assigned access}

Suppose two rights regimes leave $G$ fixed and the second shrinks each proper group's feasible menu. Every proper cost weakly rises. Every payment feasible before the change remains feasible. Thus the shortfall can only fall or stay fixed. This implication holds for any number of customers and both payment domains. An apparent improvement in funding can therefore result entirely from declining alternatives. It implies no technical improvement in the joint plant or lines.

\section{An exact construction price test}

The planner can first compare two dollar amounts. Let $S_G=G^0-G$ be the joint saving and $S_B=B^0-B$ the fall in the uncapped payment ceiling. The gap grows precisely when
\begin{equation}
 S_B>S_G+(B^0-G^0)_+ .\label{cushion}
\end{equation}
To see this, write $G-B=G^0-B^0+S_B-S_G$ and compare with $\Delta^0$. If customers initially could have paid more than the project cost, the unused margin must also be exhausted. For an initially underfunded project, each dollar of lost payment capacity increases the gap by one dollar unless offset by an investment saving. If the joint cost stays fixed, a better subgroup offer can widen the gap on its own.

Call the simultaneous change a \emph{strict reversal}, defined by $G(t)<G^0$ and $\Delta(t)>\Delta^0$. For the remainder of the price construction take three customers. Each term in (\ref{five}) is a sum of minimum costs with positive weights. Expand it by choosing one qualifying offer from each subgroup in that term. For example, the last term yields one affine function for each triple of pair offers, with weight one half on each. Let $\mathcal W$ contain all resulting affine functions. Then $B(t)=\min_{w\in\mathcal W}w(t)$. Write $k_p(t)=a_p+b_p t$ for a grand offer.

\begin{theorem}\label{price}
For signed bills, a strict reversal occurs precisely at the nonnegative prices satisfying both
\begin{align}
 &\exists p\in P_N \quad k_p(t)<G^0,\label{savings}\\
 &\exists w\in\mathcal W\quad
 \forall q\in P_N \quad w(t)+\Delta^0< k_q(t).\label{deficit}
\end{align}
The price set is a union of at most $|\mathcal W|$ intervals open relative to $[0,\infty)$, counting distinct affine functions once. An interval may include zero. For nonnegative bills the same statements hold after adding all affine expansions of $u+v$, $u+w$ and $v+w$ to $\mathcal W$ and recomputing $\Delta^0$ in that domain.
\end{theorem}
\begin{proof}
Equation (\ref{savings}) is the definition of a strict saving. Since $\Delta^0\ge0$, strict growth in the deficit is equivalent to $G(t)-B(t)>\Delta^0$. Choose an attaining bound $w$ and compare with every grand offer. Conversely any such $w$ bounds $B$ above, so (\ref{deficit}) implies strict growth even for the cheapest offer. Because all slopes are nonnegative, (\ref{savings}) defines an initial price interval or the empty set. For each fixed $w$, intersect that interval with the finitely many strict linear inequalities in (\ref{deficit}). This leaves a single interval, possibly empty. Take the union.
\end{proof}

The contrast with the stability test is useful. For a fixed joint offer $p$, recovery requires $k_p(t)\le w(t)$ for every $w$. These weak inequalities give a closed interval. Full recovery of the optimum is the union over joint offers. Strict reversal instead involves a union over weighted alternatives. Confusing these two sets can misclassify prices at equality.

\sub{A test under both procurement rules}
\begin{proposition}[Same-price comparison]\label{both}
Return to an arbitrary finite group. Use the same customers and bill domain in the two menus, and define $S_X=X^0-X$ as the saving under pooling. The joint project is cheaper and the gap grows under \emph{both} procurement rules at the same price exactly when
\begin{align*}
 \min(S_G,S_X)&>0,\\
 S_B&>\max(S_G,S_X)+(B^0-G^0)_+ .
\end{align*}
\end{proposition}
\begin{proof}
Proposition~\ref{pool} preserves the payment ceiling in each menu. As $B^0\le P^0$, we have $(B^0-X^0)_+=(B^0-G^0)_+$. Apply (\ref{cushion}) first to $G$ and then to $X$. Both savings must be strictly positive and both inequalities must hold.
\end{proof}
The smaller of the two savings determines whether both procurement costs have fallen. The larger saving sets the hurdle for a funding gap to grow under both rules. For example, a ceiling that falls by 9 against savings of 6 and 12, with no initial cushion, is sufficient for a reversal under only the first rule. In the three-customer application, compute the pooled price intervals by adding to the grand offers every sum of offers for disjoint blocks covering $N$, using the same price for all blocks. These sums remain affine with nonnegative slopes. Use $X^0,R^0$ as benchmarks in Theorem~\ref{price}. Intersect the two price sets to find reversals that survive both rules.

\sub{Why a single threshold can fail}

The lower envelopes for grand and proper groups need not change slope at the same price. Section~\ref{example} gives a network example in which a strict reversal disappears and then returns. To check endpoints, we solve (\ref{savings})--(\ref{deficit}) as half-line intersections with rational coefficients. A second method partitions the axis at all within-coalition offer intersections, then at equality with the old cost and old deficit on each affine cell. It tests endpoints and interiors separately. Enumeration concerns three customers. For many customers, forming every weighted offer explicitly may be impractical.

\section{Firm service and preventive dispatch}

The experiment holds firm service constant across investment menus. Each customer must receive its full load in every modeled state. We use four MATPOWER test networks [14]. The reference bus supplies imports. Sites $A$ and $B$ are the two highest original active demands outside the reference in descending order. All remaining buses are transit nodes. Customers 1, 2 and 3 locate at $A,B,A$. Each requests peak $s$ of 15, 25 or 35 MW. The flat profile draws $s$ throughout the day. The second draws $s/2$ for 20 hours and $s$ for four. The daily energies per customer are $24s$ and $14s$ MWh. Comparing the profiles mixes a change in shape with a change in energy.

Each site has 36 MW of protected existing demand and 36 MW of available local generation. This defines a new service contract. It excludes other original load. Every modeled withdrawal must be served in every state. No shedding is allowed. A subgroup may buy guaranteed dedicated supply for any subset of its members, removing only those increments from network demand. Dedicated supply is idealized and outside the contingency set.

\sub{Transmission and rights}

The five choices are no work, two rating increases, a parallel copy of one circuit and that copy with the smaller rating increase. Let $M$ give the original intact two-column unit transfer factors from reference to sites. Line ratings for action increment $r$ are
\begin{equation}
 K_e(r)=\max\{0.1,\sum_{i=A,B}(k_i+r)|M_{ei}|\}.
\end{equation}
The coefficient pair in MW is $(22,55)$ for pattern 1 and $(55,22)$ for pattern 2. The increment $r$ is 0, 20 or 45 MW. Archive codes 0 and 1 denote patterns 1 and 2 respectively. Rankings by $|M_{eA}|+|M_{eB}|$ select the highest row whose removal retains connectivity for the new parallel circuit. The copy has the same electrical parameters and rating. The weighted absolute sum bounds the intact flow for any two transfers in a box with side limits $k_i+r$, by the triangle inequality. Swapping 22 and 55 holds their sum fixed while reversing which location has the larger allowance. The values construct asymmetric stress tests. They carry no empirical claim about conductor ratings. The upgrade changes a bundle of lines at once.

Let $\alpha_S$ be 1 for common access or $|S|/3$ for reserved shares. The available original-line capacity is
\[
 \alpha_S K_e(0)+K_e(r)-K_e(0).
\]
The subgroup receives its entire paid increment and copy. The import cap is $60\alpha_S$ MW. Dedicated members retain their shares in the purchasing group. The grand coalition has the same rights in both cases. Under common access the same existing capacity can support two quotes considered separately. Under reserved shares the subgroup carries its specified entitlement into the alternative. These are hypothetical service agreements.

\sub{All single branch outages}

For a chosen plan, consider the intact network and the loss of each individual circuit, including the copy when present. A common net import vector $z=(z_A,z_B)$ must work in every state of a time block. The state-specific angles $\theta_o$ must satisfy
\begin{align}
 D_o^\top F_o\theta_o&=Tz, &
 |F_o\theta_o|&\le K_o,\nonumber\\
 F_o&=\mathrm{diag}(100/(x_e\tau_e))D_o .
\end{align}
Here $D_o$ is the oriented incidence matrix, $x_e$ is series reactance, $\tau_e$ is the off-nominal tap with a zero file token read as unity, and $T$ injects at the reference and withdraws at the two sites. Net imports satisfy $0\le z_A+z_B\le60\alpha_S$. The local generators can export. There are no angle limits or losses.

For a disconnected state, summing the nodal equations over an island eliminates its internal flows. An island without the source must have zero total net imports. We impose the resulting equality and ground each component in the independent reconstruction. In the 300-bus system a single outage separates both demand sites from the source. The common schedule consequently has zero total source import even in the intact state. Ignoring these events fundamentally changes the import opportunity.

\begin{table}[ht]
\setlength{\tabcolsep}{4pt}
\centering\small
\caption{Original systems and tested outages}
\begin{tabular}{lrrrc}
\toprule
Buses & Sites & Lines & Bridges & Selected rows\\\midrule
14 & 3, 4 &20&1&1, 7\\
30 & 5, 8 &41&3&1, 10\\
118&59, 116&186&9&107, 104\\
300&138, 192&411&89&83, 269\\\bottomrule
\end{tabular}
\end{table}

A bridge is an edge whose removal disconnects the graph. Most bridge outages separate no modeled demand from the source. The selected comparison retains the two highest-ranked non-bridge losses and loss of the copy if built. These are also tested in the full enumeration. Neither test covers generator trips, common-mode outages, voltage stability or protection dynamics.

\sub{Resources and chronological storage}

A site may add one 60 MW firm unit supplying up to 39 MW under stress and one 60 MW wind unit supplying up to 6 MW. At most two of the four candidates may be bought. Their purchase prices are 60 and 28 million dollars per unit respectively. Dedicated service costs 95 million dollars per member. Each group may additionally buy one 25 MW, 100 MWh storage device at either site for 20 million dollars. These prices are assumptions. The model minimizes investment, with no fuel or variable cost.

A battery starts and ends empty. It may charge at constant $c$ during the first 20 hours and discharge at constant $d$ over the remaining four hours. Charge and discharge efficiencies each equal 0.9. If $E$ is the stored energy at the transition,
\[
 18c=E,\qquad 4d=0.9E,\qquad 0\le E\le100 .
\]
Consequently $c\le5.56$ MW and $d\le22.5$ MW, below the device rating. A repeated daily schedule is feasible without an unaccounted initial charge. The prescribed windows restrict optimization and keep the chronology auditable.

In each block at site $i$, let $L_i$ include existing and non-dedicated demand, $P_i$ total local generation capability, and $r_i$ battery withdrawal, negative during discharge. With free curtailment the generation constraints reduce to
\[
 L_i+r_i-P_i\le z_i\le L_i+r_i .
\]
For a fixed battery site the endpoints are affine in $E$. Feasibility requires one $E$ and two block vectors satisfying all security constraints. A dedicated-only plan with no investment in the grid is feasible at zero net imports, so no subgroup is removed for infeasibility.

\sub{Construction costs and comparisons}

A cost here is the one-time incremental investment for admissible service. Existing facilities are treated as sunk. A zero-cost offer therefore means no additional modeled capital. Customers would still consume energy and may incur operating costs. Comparing alternatives with materially different fuel, timing or replacement costs would require discounted lifetime cash flows on a common basis.

The reference line prices use two Illinois entries from the March 2026 draft exploratory workbook of the Midcontinent Independent System Operator [15]. For single-circuit 345 kV construction the modeled unit costs are 3.859706 million dollars per mile for a new line and 0.787275 million for reconductoring. The source is the \emph{Exploratory cost data} sheet, cells L3 and L63. These entries set the scale of the example. Project-specific routing and bids would be required for a construction estimate.

We assume six equivalent miles for a new circuit and 25 or 55 equivalent miles of bundled reconductoring. We round component prices once to the nearest thousand dollars. The five slopes, in millions, are $0$, $19.682$, $43.300$, $23.158$ and $42.840$. The multiplier $t$ scales only those prices. Neither route miles nor changes in transfer capacity were estimated from actual facilities. The same prices on different test networks help isolate the mechanism but prevent a regional cost interpretation.

All four systems are crossed with two rating patterns, three peaks and two demand profiles. Within each of the 48 designs, compare the full menu with the same resources on the fixed network. The reference comparison uses signed bills, every individual branch loss, common access, storage availability and $t=1$. Its endpoint requires a strict investment saving and a strict increase in the gap in the same design. We also vary rights, outage coverage, storage eligibility and prices. The design recorded before calculation specified the access and price sensitivities, including $t=0.5$ and $t=2$. We selected the illustrative combination and added the pooling and continuous price comparisons after seeing the discrete results.

\section{Results}

\sub{Lower investment and the incidence of underfunding}

At the reference price, 14 of 48 plans become cheaper when the transmission options are added. Twelve of the 14 gaps narrow, two stay fixed and none widens. Of the 34 plans whose cost stays fixed, 11 develop a larger gap and 23 show no change. All 11 increases therefore occur without an investment saving. In those designs the new options affect what one or more subgroups could do on their own. Of these 11 cases, three still show a widening residual after disjoint procurement. With reserved shares only one of the 11 retains a widening gap, and none retains a widening residual. These comparisons hold the design and reference price fixed.

The number of designs with an uncovered balance rises from 29 to 31. Yet the sum of their shortfalls falls from 872.000 to 708.032 million dollars. Fig.~\ref{migration} reconciles the results. Three gaps of 35 close. Five new gaps total only 12.862, and the 26 designs with a continuing gap improve by 71.830 in aggregate. The other 14 remain fully funded. The totals give each constructed design equal weight. They measure neither an expected loss nor a regional capital requirement.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.0125cm,font=\scriptsize]
\foreach \y in {700,750,800,850,900}{
 \draw[gray!25] (.20,\y-675) -- (7.68,\y-675);
 \node[left] at (.20,\y-675) {\y};
}
\draw[navy] (.20,0)--(7.68,0);
\foreach \a/\b/\c/\d/\col in {.36/1.44/0/197/navy,1.94/3.02/92/197/sea,3.52/4.60/20.17/92/sea,5.10/6.18/20.17/33.032/orange!85!black,6.68/7.76/0/33.032/navy}{
 \fill[\col] (\a,\c) rectangle (\b,\d);
}
\foreach \a/\b/\c in {1.44/1.94/197,3.02/3.52/92,4.60/5.10/20.17,6.18/6.68/33.032}
 \draw[gray,dashed] (\a,\c)--(\b,\c);
\node[above] at (.90,197) {872.000};
\node[above] at (2.48,197) {$-105.000$};
\node[above] at (4.06,92) {$-71.830$};
\node[above] at (5.64,33.032) {$+12.862$};
\node[above] at (7.22,33.032) {708.032};
\foreach \x/\labela/\labelb in {.90/Fixed/network,2.48/Closed/3 designs,4.06/Persisted/26 designs,5.64/Opened/5 designs,7.22/Expanded/menu}
 \node[below,align=center] at (\x,0) {\labela\\\labelb};
\node[anchor=west,font=\scriptsize\bfseries] at (-.32,250) {Sum of funding gaps (million dollars)};
\node[left] at (.20,0) {675};
\end{tikzpicture}
\caption{Reference comparison. Bars between the two totals give the change in each group of designs. The vertical scale begins at 675 million dollars. The 14 designs funded in both menus contribute zero.}\label{migration}
\end{figure}

\begin{table}[ht]
\setlength{\tabcolsep}{4pt}
\centering\small
\caption{Expansion versus a fixed network, 48 designs per row}\label{panel}
\begin{tabular}{lrrrrr}
\toprule
Treatment & Saves & Rises & Flat & Falls & Gap\\\midrule
Reference &14&0&2&12&31\\
Reserved shares &14&0&6&8&13\\
Selected outages &40&4&5&31&34\\
No storage &16&0&2&14&32\\
Half price &21&6&3&12&31\\
Double price &3&0&0&3&27\\\bottomrule
\end{tabular}

\smallskip
\parbox{\columnwidth}{\footnotesize Saves counts lower grand costs. Rises, Flat and Falls count gap changes among those savings only. Gap counts all unfundable groups with expansion. Each treatment changes one reference assumption.}
\end{table}

\sub{Rights and physical constraints}

Reserved shares leave all 48 joint costs unchanged and reduce the shortfall in 19 cases. The other 29 gaps stay fixed. This is the predicted direction because departing customers retain less existing capacity. It is not evidence that assigning rights creates new physical capacity.

The full security rule raises the optimized joint cost relative to the selected outages in 40 cases. This comparison holds the investment menu fixed. Table~\ref{panel} instead counts 40 savings from expanding the menu under selected outages. Of 48 designs, 38 satisfy both comparisons, two only the first, two only the second and six neither. Mean cost with expansion rises from 99.450 to 138.869 million dollars. The strict event appears four times under selected outages and disappears at the reference full test. This matched comparison isolates coverage within this model. Both rules permit the same investments. Under full outage coverage, the 14-, 30-, 118- and 300-bus networks have five, five, four and zero cheaper plans, respectively. The source separation described in Section IV explains why an increase in line ratings alone cannot restore imports in the last network.

Storage availability lowers the optimized joint bill in 13 cases relative to the no-storage treatment. For example, the 14-bus system with the first pattern and a 25 MW varying request allows a minimum-cost plan with firm generation at $A$ and storage at $B$. It stores approximately 81.28 MWh, charging at 4.52 MW and discharging at 18.29 MW. The price falls from 120 to 80 million dollars. This comparison reflects the assumed low storage price and prescribed charge window.

\sub{A funding rule is a separate decision}

For each three-person game we computed Shapley charges by averaging each customer's incremental cost over all six arrival orders, taking the cost of the empty group as zero. In the primary expansion panel, 32 vectors violate a coalition ceiling and 31 games admit no signed funding vector. In one game another allocation removes the objection. Forbidding credits changes no budget-capped recovery in any of the 2,304 discrete games. The counterexample in Section II and the fixed-quantity comparison in Appendix~\ref{fixed} show why this agreement cannot be assumed in a new application.

\section{The reversal and its price range}\label{example}

\sub{The difference between a bad bill and a funding gap}
The lone reference case in which the Shapley bill fails despite feasible recovery is the 14-bus system, second rating pattern and flat 35 MW requests. The three individual ceilings in millions are $(43.300,60,43.300)$. Every pair ceiling is 102.840. The Shapley rule asks each outer customer for approximately 43.777, exceeding each outside offer by about 0.477. The alternative $(43.300,53.082,43.300)$ covers 139.682. Its largest pair bill is 96.382. Here a change of allocation solves the problem. In the opening case no analogous adjustment exists.

\sub{A reversal with reserved access}
The introduction uses the first rating pattern on the 14-bus system, three 35 MW requests at half load for 20 hours and full load for four, reserved shares, all circuit losses and half-price construction. Table~\ref{strong} shows all seven nonempty groups. Values are millions of dollars throughout this section.

\begin{table}[ht]
\caption{Offers with reserved shares and 35 MW requests}\label{strong}
\centering\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{lrr}
\toprule
Customers or bound & Fixed network & Expansion allowed\\\midrule
1 or 3 alone & 60.000 & 57.841\\
2 alone &60.000 &60.000\\
1 and 2, or 2 and 3 &108.000&81.650\\
1 and 3 &80.000&80.000\\
Joint investment $G$ &140.000 &129.650\\\midrule
Best disjoint alternative $P$ &140.000&139.491\\
Half the pair sum $H$ &148.000&121.650\\
Maximum recovery & 140.000 &121.650\\
Minimum shortfall &0.000&8.000\\\bottomrule
\end{tabular}
\end{table}

The fixed plan buys two firm resources and storage. One expanded optimum substitutes wind for one firm unit and adds the larger rating increase. It costs $60+28+20+21.650=129.650$. Either pair spanning the two sites can dispense with wind and storage, paying $60+21.650=81.650$. The two customers at the same site can still use a firm unit and storage for 80. The pair bound $H$ falls by 26.350. Its original margin $H^0-G^0=8$ belongs to that bound alone. The cheaper disjoint offer already limits recovery to $B^0=P^0=G^0=140$. Thus the unused margin in (\ref{cushion}) is zero. The collectible ceiling falls by $S_B=18.350$, against a saving $S_G=S_X=10.350$. The gap grows by exactly 8.

Bills $(40,60,40)$ cover the original project. With expansion, bills $(40,41.650,40)$ meet all three pair constraints at equality. They prove the 121.650 ceiling attainable, and every additional dollar would violate at least one constraint. Even the cheapest disjoint alternative costs 9.841 more than the new project. Thus the shortfall survives the pooling test in (\ref{split}). A test based only on disjoint partitions misses the shortfall because it never has to accommodate all three pair objections in the same bill.

The pair bound also quantifies how much a review of exit costs would have to change. Suppose a documented expense of $f$ million per departing member applies only to separate procurement. This illustrative expense adds $|S|f$ to each proper quote. Each of the five bounds then rises by $3f$. An expense of 2 per member leaves 2 uncovered. At $8/3$ per member full funding becomes possible. The calculation identifies a break-even level for a factual investigation. It supplies no basis for imposing a fee.

\sub{Why the common-access result is more fragile}
Consider the same network and first pattern with 15 MW flat requests and common access. Customers 1 and 3 each need zero incremental investment alone. Charging customer 2 its own offer and the other two zero satisfies all pair bounds. At half price, that offer falls from 28 to 9.841, while the joint plan falls from 60 to 49.650. The gap grows by 7.809. At reference prices the gap grows to 40.318 but the joint plan still costs 60. There is then no strict saving.

The two zero quotes deserve attention. Customers 1 and 3 use the same site. Serving them together costs 60 on the fixed network even though each can be added individually without new capital. Their individual offers draw on the same spare capability. One cannot infer a feasible zero-cost joint dispatch by combining them.

\begin{table}[ht]
\caption{Diagnosing deficits under alternative access terms}\label{fragile}
\centering\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{lrrrrr}
\toprule
Access, price & Gap & $P<G$ & $H<G\le P$ & $R>0$ & $L,R>0$\\\midrule
Common, 1 &31&28&3&4&1\\
Common, 0.5 &31&30&1&3&2\\
Reserved, 1 &13&13&0&0&0\\
Reserved, 0.5 &17&14&3&3&0\\\bottomrule
\end{tabular}
\smallskip
\parbox{.98\columnwidth}{\footnotesize Each row covers 48 expanded menus. Gap counts $\Delta>0$. The next two columns partition that count. The last two count positive residuals and cases with both components positive, respectively.}
\end{table}

Table~\ref{fragile} distinguishes two ways of reading the same shortfall. At reference prices and common access, 28 designs have a cheaper disjoint split and three others have a gap explained entirely by pair offers. Four designs retain a positive gap after pooling. The fourth lies among the 28 because both mechanisms operate at once.

Consider the 30-bus system, pattern 2, with varying 25 MW requests. Here $G=120$, $P=119.364$ and $H=109.682$. Splitting the group explains only $0.636$ of the $10.318$ shortfall. Even if the quoted split is available, a further $9.682$ remains uncovered. The offers that explain why a gap first appears can differ from those that determine its size.

Across the 48 common-access reference designs, the two components sum to 687.396 and 20.636 million dollars respectively. The first component is sensitive to how existing capacity is assigned. With reserved shares the joint investment choices remain unchanged and all 13 positive reference gaps disappear under pooling. This diagnostic grants hypothetical access to disjoint offers. A simultaneous engineering study could value those offers differently.

\sub{Two distinct price intervals}
The 30-bus system with the first pattern and flat 15 MW additions illustrates why a single break-even price can be misleading. The fixed-network individual costs are $(28,60,28)$. Pairs 12 and 23 each cost 88, whereas pair 13 costs 60. The joint cost is 120, the ceiling is 116 and the gap is 4. With construction, the lower envelopes are
\begin{align*}
 a=c&=\min(28,19.682t),\\
 b=v&=\min(60,28+43.300t),\\
 u=w&=\min(88,60+19.682t,56+43.300t),\\
 G&=\min(120,60+43.300t).
\end{align*}
Here $u,v,w$ are the offers of pairs 12, 13 and 23. The sum of singleton offers binds throughout. Indeed $2a\le b$ by comparing each branch, and $a+b\le u$ since it is at most every term in the minimum for $u$. Thus bills $(a,b,a)$ satisfy all pair bounds and $B=2a+b$.

Joint savings end at $600/433$. Before that point, $a=19.682t$. Customer 2 stops benefiting from the price-sensitive offer at $320/433$, where $28+43.300t=60$. On the saving region the gap is
\[
 \Delta(t)=
 \begin{cases}
 32-39.364t & 0\le t\le 320/433,\\
 3.936t & 320/433<t<600/433 .
 \end{cases}
\]
The first branch falls because the three outside prices rise faster in total than the joint cost. After customer 2 switches, the two remaining increases no longer keep pace with the joint cost. Requiring a gap strictly above 4 gives
\[
 [0,7000/9841)\ \cup\ (125/123,600/433).
\]
At the first two positive endpoints the gap equals 4. The last endpoint gives equality of joint costs. At $t=1$ the gap is 3.936. At $t=1.2$ it is 4.7232.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=6.4cm,y=.73cm,font=\scriptsize]
\fill[sea!10] (.56,0) rectangle (.71131,4.25);
\fill[sea!10] (1.01626,0) rectangle (1.38568,4.25);
\foreach \g in {2,4,6,8,10}{\draw[gray!30] (.56,{(\g-2)*.5})--(1.47,{(\g-2)*.5});\node[left] at (.56,{(\g-2)*.5}) {\g};}
\draw[->] (.56,0)--(1.5,0);
\draw[navy,dashed] (.56,1)--(1.47,1);
\draw[sea,thick] (.56,{(32-39.364*.56-2)/2})--({320/433},{(3.936*320/433-2)/2})--({600/433},{(3.936*600/433-2)/2});
\foreach \p in {.71131,1.01626}{\draw[sea,fill=white,thick](\p,1)circle(2pt);}
\draw[sea,fill=white,thick]({600/433},{(3.936*600/433-2)/2})circle(2pt);
\draw[gray,densely dotted](.73903,0)--(.73903,3);
\node[anchor=west] at (.74,3.15){Customer 2 changes plan};
\node[anchor=west] at (1.05,2.25){Gap exceeds 4 again};
\node[anchor=west] at (.56,4.65){Funding gap (million dollars)};
\foreach \p in {.6,.8,1,1.2,1.4}{\node[below] at (\p,0){\p};}
\node at (1.01,-.85){Construction price multiplier};
\end{tikzpicture}
\caption{Detail of the 30-bus example near the change in slope. Shading marks a lower joint cost and a larger gap. The first region extends to zero. The curve stops when joint savings end. Open circles exclude equality from the strict event.}
\end{figure}

For this example $B=P$ throughout. Pooling therefore leaves zero residual shortfall at every price, erasing both intervals. The change of slope explains the standalone result. The ability to combine the offers determines whether it matters for the second procurement rule.

\sub{Which results survive a change of procurement rule?}
\begin{table}[ht]
\centering\small
\caption{Designs with at least one strict reversal}\label{comparison}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llrrr}
\toprule
Access & Prices tested & Standalone & Pooled & Both\\\midrule
Common & $t=0.5$ & 6 & 2 & 0\\
Reserved & $t=0.5$ & 4 & 3 & 1\\
Common & $t\ge0$ & 16 & 4 & 0\\
Reserved & $t\ge0$ & 9 & 4 & 2\\\bottomrule
\end{tabular}\par\smallskip
\parbox{.98\columnwidth}{\footnotesize Each row covers the same 48 full-security designs with storage available. Both requires a single price satisfying both rules. Each design counts at most once per column.}
\end{table}

Table~\ref{comparison} reports the exploratory price analysis. Under common access 13 standalone price sets have one interval, three have two and 32 are empty. One 30-bus design reverses under both rules at different prices. With the second pattern and varying 35 MW requests, the standalone interval ends at $200/433$ and the pooled interval starts above $500/1071$. They do not overlap.

With reserved shares, two designs reverse at a common price under the two rules. Both use the 14-bus system. For the varying 35 MW requests in Table~\ref{strong}, the intersection is $[0,10000/11809)$. For flat 25 MW requests with the second pattern, the intersection is
\[
 (16000/11809,\,600/433)\approx(1.35490,\,1.38568).
\]
To see why the second interval is narrow, the fixed project costs 120, its payment ceiling is 118 and its gap is 2. Near this interval, $G=60+43.300t$, $u=w=60+19.682t$ and $v=60$, giving $H=90+19.682t$. The cheapest disjoint offer still costs 120. The gap exceeds 2 only when $23.618t>32$ while a saving requires $43.300t<60$. At $t=1.375$, the project saves 0.46250 and the gap grows by 0.47475. Neither the reference nor the half-price treatment detects this case.

Pooling can also produce a reversal of its own. Keep reserved shares, the first pattern and the half price in Table~\ref{strong}, but make each 35 MW request flat. The fixed project costs 215 and its gap is 35. Pooling lowers the fixed cost to 180 and closes that gap. With expansion the cost is 129.841 and the gap is 7.366 under either rule. The same expansion thus reduces the standalone deficit by 27.634 but increases the pooled deficit by 7.366. A report of how many reversals survive pooling alone would miss this change of benchmark.

\section{How much can relative line prices change?}\label{spreadsection}

The multiplier in Theorem~\ref{price} can change which plan a group buys. A different question arises when the scope of work is settled and individual line estimates are uncertain. Could repricing the same work restore full funding? The following test uses the quantities in each quote and requires no estimate of the probability of a price change.

Let $u_e(S)\ge0$ be the fixed quantity required on line $e$ by group $S$, with any construction rounding already applied. Take $C_S(p)=\sum_e p_e u_e(S)$, including $G(p)=C_N(p)$. Measure all prices in units of the lowest positive line price, so $1\le p_e\le K$. All prices must be strictly positive. Let $\Delta(p)$ denote the gap in (\ref{cap}) with the corresponding joint cost. We use separate offers throughout this test.

Choose nonnegative weights $\lambda_S$ on proper nonempty groups such that $\sum_{S\ni i}\lambda_S=1$ for every customer $i$. In the opening example each pair has weight one half. Define
\begin{align*}
 a_e&=u_e(N)-\sum_S\lambda_S u_e(S),\\
 P_\lambda&=\sum_e(a_e)_+,\qquad L_\lambda=\sum_e(-a_e)_+ .
\end{align*}
A positive $a_e$ means the joint project needs more work on that line than the weighted alternatives. A negative $a_e$ identifies a line where a price increase can weaken the objection.

\begin{theorem}[Relative line prices]\label{spread}
For either bill domain and any such balanced collection,
\begin{equation}
 \Delta(p)\ \ge\ \sum_e p_e a_e\ \ge\ P_\lambda-KL_\lambda .
 \label{spreadbound}
\end{equation}
The second inequality is exact as a minimum of the weighted objection over the box $[1,K]^E$, where $E$ is the set of lines.
\end{theorem}
\begin{proof}
For every feasible bill, balancedness gives
\[
 x(N)=\sum_S\lambda_S x(S)\le\sum_S\lambda_S C_S(p).
\]
Apply the inequality to an attaining bill from Lemma~\ref{attain}. Subtract from $G(p)$ and interchange the finite sums. Taking the positive part preserves the lower bound. A term with $a_e\ge0$ is smallest at $p_e=1$ and a term with $a_e<0$ at $p_e=K$. These choices are jointly feasible in the box.
\end{proof}

Thus $P_\lambda>KL_\lambda$ rules out full funding over the entire range. When $L_\lambda=0<P_\lambda$, every strictly positive price vector fails. At equality the selected objection can disappear while another remains. Establishing a sharp cutoff therefore requires a bill satisfying \emph{all} ceilings at the proposed boundary. Fixing the work is essential. Once a group can switch construction plans or redispatch to change quantities, its new quote must enter the comparison.

\sub{What the bound detects}

Appendix~\ref{fixed} gives a separate fixed-flow experiment with three to eight customers on four networks. The unit-price case leaves 422 of 640 designed games without a signed allocation. One balanced certificate per game proves that at least 312 fail under every spread through five to one. Of these, 153 fail under every strictly positive price vector.

In the 128 designs with full common access, the first price vector permitting \emph{any} full recovery has spread $K_*\simeq6.379916$. An explicit bill funds one 118-bus case at the boundary without credits. Ratings matter independently. With a different synthetic rating rule, six of 16 full-access cases with 25 MW construction modules recover their costs at equal prices. These results describe the specified stress designs. They give no estimate of the incidence of shortfalls in utility projects.

\section{What a planner should verify}
A contribution study should preserve a separate record of the service obligation, the least expensive feasible investment and each outside offer. For each offer, specify the customer group, load profile, delivery date, firm import rights, security criterion and costs already committed. Reprice all groups when the scope of the upgrade changes. A single revised estimate for the joint facility cannot reveal the loss of payment capacity.

\sub{Which evidence could change the decision?}
If a proposed bill fails, test whether another bill covers the project. The Shapley example permits a different split and requires no additional funding. In Table~\ref{strong}, all three pair limits bind. Revising a singleton estimate while those limits remain binding cannot raise the ceiling. Holding the joint cost fixed, the sum of pair quotes must rise by at least 16 million dollars to close an 8 million dollar gap. The individual and disjoint constraints must still be rechecked. That gives the planner a numerical target for the review of exit obligations.

If a disjoint split is cheaper, ask whether its component offers depend on the same unused capacity. A useful follow-up is to require concurrent service for the proposed groups and reoptimize the common network. This tests whether the quoted saving could actually be realized. The shared 15 MW opportunity and the mixed 25 MW example above give different reasons to conduct that study. In the former, pooling eliminates the entire shortfall. In the latter, an uncovered balance remains even if the split can be delivered.

\sub{Which promises are enforceable?}
A common capacity assumption values what a subgroup could claim in its separate study. Its credibility depends on priority, restudy terms and existing reservations. A fixed rule for the remaining customers can still yield one price per group. If their organization changes the terms, the response must be specified as in Section II. Likewise, where the agreement rules out credits, use the nonnegative ceiling for the decision and retain the signed ceiling to measure the cost of the restriction.

\sub{Who else might benefit?}
Before commitment, a customer may be able to move or arrange dedicated supply. Nonrefundable payments or continued service obligations can later alter that choice. An administratively fixed obligation also changes the meaning of a voluntary ceiling. When an upgrade helps existing customers or relieves congestion elsewhere, their benefits require a distinct counterfactual. The uncovered balance alone measures neither their benefits nor a justified contribution from them. Operating expenses, losses and differences in asset lives belong in a lifetime comparison before making an investment decision.

\section{Verification and limitations}

\sub{Separate numerical formulations}

The primary calculation obtains line-outage transfer factors by a rank-one update on connected states. It~balances island columns with local references for bridge losses and adds the physical island equalities. In the two-site injection space we remove redundant normalized line rows using their convex hull. Eliminating the two net imports in each block leaves affine inequalities in battery energy. Their intersection with $[0,100]$ determines feasibility.

The check implementation rebuilds nodal matrices after each loss, grounds each component separately and recomputes its transaction factors. It constructs the secure polygon and tests each operating box against it using separating axes. Every polygon edge normal and both box axes are checked. The two implementations agree on all 285,120 configurations, including repeated options and controls. Their largest absolute discrepancy in minimum feasible stored energy is below $3.1\times10^{-10}$ MWh. They share source data, input transformations, outage ranking, hull reduction and scenario definitions. The agreement establishes numerical consistency under those shared assumptions.

Across 2,304 cost games we test 4,608 exact rational payment and dual certificates conditional on numerical eligibility. A feasible dual covers each customer exactly once for signed bills and at least once for nonnegative payments. Equality with the feasible payment total certifies optimal recovery. These certificates include the grand cap. For the continuous analysis two exact methods agree on all 192 price sets (48 designs, two rights regimes and two procurement rules), including endpoint inclusion. They share the numerical eligibility tables. We also checked the archived common-access intervals and all seven subgroup costs at the three stated prices in both menus and both rights regimes.

\sub{Mathematical verification}
The formalization in Lean 4 establishes attainment of the payment ceiling for a finite roster with nonnegative subgroup quotes. It proves that disjoint pooling preserves every feasible bill, that the shortfall decomposes as in Proposition~\ref{pool}, and that Proposition~\ref{both} is necessary and sufficient under either bill domain. The three-customer proofs cover the signed and nonnegative formulas separately. In particular, the same-price test does not require the original project to be fully funded.

For Theorem~\ref{price}, the formal argument starts with finite affine families whose minima equal the joint cost and the payment ceiling. It proves the price characterization and the relatively open interval representation. Given the numerical offers, the formal calculations also cover the ceiling and break-even expense in Table~\ref{strong} and the two reserved-access price intervals in Section~\ref{example}.

The electrical program determines which plans enter those affine families. We compared the reduced formulas for the two reserved cases against all 70 cost lines from their eligibility tables. Each discarded line has an alternative with no larger intercept or slope, so it cannot improve the minimum at a nonnegative price. This comparison, the network feasibility calculations and the counts across designs are computational checks. The numerical comparison and the Lean proofs share the stated offers.

For Theorem~\ref{spread}, the formal proof starts with a finite roster, nonnegative quantities for proper groups and a balanced collection. It establishes the bound for both bill domains, constructs the minimizing prices for the selected objection and proves strict exclusion below a certified threshold. Appendix~\ref{fixed} separates the checks on reduced integers from the reconstruction of network quantities.

\sub{Scope of the inference}

Every tested circuit loss must leave injections unchanged. A grid operator able to change output, shed interruptible demand or call reserves could serve additional plans. Conversely, generator unavailability, voltage requirements, substation work and simultaneous outages can narrow the menu. A two-block battery cannot represent uncertain multi-day charging access. Identical prices across networks and aggregate mileage are strong simplifications.

The test holds the joint price fixed when a group contemplates departure. A competitive entry model with endogenous rationing or a sequential queue may change both the available capacity and the cost to the remaining customers. Applying the present test would then require new offers derived under that process.

\section{Conclusion}
A planner can reduce the cost of serving a group while making it more difficult to finance the service. The decisive comparison is between the investment saved and the payment capacity lost after allowing for any unused initial margin. If disjoint offers can be combined, both the original and expanded investment benchmarks must be recalculated.

The reference experiment gives a useful reason to perform the comparison even when expansion saves nothing. None of the 14 cheaper plans has a larger gap, but 11 unchanged investments become harder to fund. Five of those had previously been fully funded. In the price sensitivities, only two reserved-access designs exhibit a reversal under both procurement rules at a common price. No common-access design does so.

For a proposed upgrade, report the joint cost, an attainable bill, the binding subgroup offers and what changes if the disjoint quotes can be combined. When the work is fixed, identify the lines whose prices could remove the objection and check whether the required spread is credible. These quantities distinguish a dispute over shares from a shortfall that calls for a fresh examination of service rights, alternative projects or additional beneficiaries.

\section*{Acknowledgment and availability}
Justin Candler directed the research. OpenAI ChatGPT assisted with the mathematics, formal proofs, numerical analysis, software, figures and drafting. Google Gemini and Anthropic Claude supplied automated comments on earlier work. The replication archive (\href{https://doi.org/10.5281/zenodo.25310768}{10.5281/zenodo.25310768}) contains the source for this article, the numerical inputs and the proof records. The constructed examples do not represent actual customer quotations.

\appendices
\setlength{\intextsep}{6pt}
\setlength{\textfloatsep}{7pt}
\renewcommand{\arraystretch}{1.02}
\section{Fixed quantities, access and relative prices}\label{fixed}
To isolate line prices, we hold the transactions and reactances fixed and allow only independent thermal uprates. Costs here measure price-weighted MW of line uprating. The dollar results in Sections IV--VI concern optimized plans.

\sub{Reconstructing the quantities}
On the 14-, 30-, 118- and 300-bus MATPOWER cases [14], take the $n=3,4,6,8$ largest positive active demands outside the reference in descending order, breaking ties in file order. They select distinct locations. Each customer has 20 MW of base demand, retained in every study, and requests 30 MW more. All transfers originate at the reference. Let $H_{ei}$ be the signed line flow per MW delivered to $i$ under lossless direct current flow with fixed reactances and tap ratios. Set
\begin{align*}
 b_e&=20\sum_i H_{ei},\qquad z_e(S)=30\sum_{i\in S}H_{ei},\\
 T_e&=\max\{0.1,\sum_i k_i|H_{ei}|\}.
\end{align*}
The MW coefficients $k_i$ alternate between 22 and 55 in either order. Ratings reset for each $n$. The comparisons do not track growth of one network under unchanged conditions.

A subgroup can claim fraction $f(S)=\rho+(1-\rho)|S|/n$ of each spare directional margin in its separate study. The fraction $\rho$ measures common access under a counterfactual agreement. It confers no actual queue priority. For nonempty $S$ the required increase is
\[
 q_e(S)=\max\{0,\ |z_e(S)+f(S)b_e|-f(S)T_e\}.
\]
Set $u_e(S)=q_e(S)$ for divisible construction and $u_e(S)=m\lceil q_e(S)/m\rceil$ for modules $m=5,25,100$ MW. Crossing five access levels $\rho=0,1/4,1/2,3/4,1$ with networks, sizes, patterns and technologies yields 640 games.

\sub{How access and rounding limit recovery}
For each line requiring work at $N$, select its binding direction $\sigma_e\in\{-1,1\}$ and set $h_e=T_e-\sigma_e b_e$. On inactive lines set $\sigma_e=h_e=0$. Write $H_*=\sum_e p_e h_e$, let $G_0$ denote the divisible cost, and put $D_m=G-G_0$. The supporting charges
\[
 d_i=\sum_e p_e(30\sigma_e H_{ei}-h_e/n)
\]
sum to $G_0$. Every subgroup can be tested in these same directions. Its rounded quote is at least $d(S)-\rho H_*(1-|S|/n)$. Deducting $\rho H_*(1-1/n)$ from each customer's charge covers this deduction for every nonempty group. Since zero is feasible, the signed gap obeys
\[
 0\le\Delta_{\rm signed}\le \min\{G,D_m+(n-1)\rho H_*\}.
\]
With reserved shares and divisible construction, signed charges therefore always suffice. The argument uses additive transfers. If an upgrade changes reactance or dispatch, a direction selected for the grand plan need no longer support the alternative offers. The ceiling in (\ref{cap}) remains meaningful once the new offers are calculated.

\sub{Price schedules and rating controls}
Rank the branches by absolute series reactance, breaking ties by row order. Split after the lower half, rounding its size down. Apply a multiplier of two or five to one half and leave the other at one. Rankings provide a deterministic stress test without assigning a dollar value to reactance.

\begin{table}[!ht]
\caption{Funding failures in 640 fixed-quantity games}\label{rankprices}
\centering\footnotesize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Higher price on&Signed&No credits&Restored&Lost&Reversals\\\midrule
Equal prices&422&429&--&--&7\\
Lower half, $2\times$&419&423&8&5&6\\
Upper half, $2\times$&425&435&3&6&6\\
Lower half, $5\times$&423&427&8&9&7\\
Upper half, $5\times$&433&446&4&15&7\\\bottomrule
\end{tabular}\par\smallskip
\parbox{\columnwidth}{\footnotesize Restored and lost compare signed feasibility with equal prices at identical design keys. The last column counts lower cost and a larger signed gap in 192 matched timing comparisons per schedule.}
\end{table}

At equal prices the restriction on credits eliminates seven of 218 feasible games and deepens 89 existing deficits. Five of 32 divisible games with $\rho=0$ require credits for full funding. At $\rho=1/4$, the five price schedules leave 28--30 of 32 divisible games unfunded, compared with 5--10 under 100 MW modules. Larger modules can make the separate offers more expensive even when they raise joint cost.

Replace $T_e$ by $\max\{0.1,|b_e|+10\sum_i|H_{ei}|\}$. This control uses one pattern, three fractions $0,1/2,1$ and two technologies, divisible and 25 MW. At $\rho=1$ all 16 divisible games still fail. In the 25 MW cases six of 16 are feasible at equal prices and five of 16 under each other schedule. All 32 corresponding primary 25 MW designs fail under every schedule.

\sub{A sharp lower limit on price dispersion}
One optimal balanced collection per unit-price failure certifies at least 379, 312 and 276 exclusions at $K=2,5,10$, respectively. At full access one change of collection gives a sharp result.

In the 118-bus case, reference 69, use buses $59,116,90$ for $A,B,C$ in that order, divisible uprating and coefficients $(22,55,22)$. Give weight one to each of $\{B\}$ and $\{A,C\}$. Define $K_*=P_\lambda/L_\lambda$ for this partition. Here $L_\lambda>0$ and
\[
 6.3799160<K_*<6.3799161.
\]
For every other case the retained certificate satisfies $P_\lambda>K_*L_\lambda$. Thus all 128 fail under either bill rule for every price spread strictly below $K_*$. At equality price the 35 lines with $a_e<0$ at $K_*$ and the other 151 at one. The bill $(C_{AB},0,G-C_{AB})$ funds the project, as Table~\ref{endpoint} shows. This deliberately chosen vector establishes existence at the boundary.

\begin{table}[!ht]
\caption{Attaining bill in the 118-bus case}\label{endpoint}
\centering\footnotesize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrr@{}}
\toprule
Group & Ceiling & Collected\\\midrule
$A$&385.171&374.695\\
$B$&0&0\\
$C$&645.100&644.252\\
$AB$&374.695&374.695\\
$AC$&1018.947&1018.947\\
$BC$&660.319&644.252\\
$ABC$&1018.947&1018.947\\\bottomrule
\end{tabular}\par\smallskip
\parbox{\columnwidth}{\footnotesize Relative price units. The feasibility test uses exact amounts before rounding. The grand row gives the project cost and the sum of the bills.}
\end{table}

\sub{Why the sign of a bill matters}
For the timing comparison give each customer 30 and 10 incremental MW in two 12-hour blocks. Reverse the blocks for alternating customers while preserving each peak and 480 MWh of daily energy. On each line take the larger requirement before rounding. Use the two primary patterns, three fractions $0,1/2,1$ and the divisible and 25 MW choices. At unit prices all 192 joint costs fall while seven signed gaps rise.

On the 14-bus system choose sites $3,4,9$, reference 1, coefficients $(55,22,55)$, $\rho=1/2$ and 25 MW modules. Price the upper half at $k\ge1$ and the other lines at one. Only $B$ reverses its timing. Table~\ref{timing} gives the complete comparison.

\begin{table}[!ht]
\caption{Cost of changing the timing of one load}\label{timing}
\centering\footnotesize\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrr@{}}
\toprule
Group&Coincident peaks&Staggered peaks\\\midrule
$A$&$25k$&$25k$\\
$B$&$25$&$25$\\
$C$&$100+200k$&$100+200k$\\
$AB$&$75+25k$&$25$\\
$AC$&$100+175k$&$100+175k$\\
$BC$&$150+175k$&$0$\\
$ABC$&$100+50k$&$75$\\\bottomrule
\end{tabular}
\end{table}

Before staggering, $(25k,25,75+25k)$ funds the entire project. After staggering the $A$ and $BC$ ceilings bound recovery by $25k$. With $r=\min\{25k,75\}$, bills $(r,25-r,r-25)$ attain the capped maximum. The signed gap is $(75-25k)_+$. At $k=3$ a credit of 50 to $B$ permits full recovery.

If credits are forbidden, the zero ceiling on $BC$ forces both bills to zero. The $AB$ ceiling leaves at most 25 for $A$, attained by $(25,0,0)$. The shortfall remains 50 for every $k\ge1$. Even an apparently decisive change in the signed result can leave the actual financing decision unchanged.

\sub{Verification boundary}
The five schedules applied to 640 primary, 192 staggered and 96 alternative-rating games give 4,640 cost tables. A second implementation sharing the rational flow factors reconstructs every table and checks all 9,280 primal and dual solutions. The price schedules were specified following the original study. The search for a sharp endpoint and the continuous timing example followed those comparisons.

Lean checks Theorem~2 in \texttt{Spread.uniformGap} and \texttt{Spread.corner}. The four \texttt{SpreadData} proofs verify the bracket, 127 strict comparisons, the limiting equality and all seven bill checks in common integer units. The map from the network data to these integers remains a computational check.

\clearpage
\IEEEtriggeratref{9}

\clearpage\onecolumn
\begingroup\small\setlength{\parskip}{5pt}\setlength{\parindent}{0pt}
{\Large\bfseries\color{sea} Citation and replication}\par
Candler, J. (2026). \emph{Can Transmission Expansion Widen a Funding Gap? A Core-Based Price Test} (Version 2.3.1). Zenodo. \href{https://doi.org/10.5281/zenodo.25310708}{10.5281/zenodo.25310708}\par
Justin Candler \quad Nous Enterprises LLC \quad ORCID 0009-0000-8579-5495\par
\textbf{Replication code, data and Lean proofs.} \href{https://doi.org/10.5281/zenodo.25310768}{10.5281/zenodo.25310768}\par
Use this version for the computations and proof records cited here. The archive includes an integrity manifest, source files and verification instructions.\par
\textbf{Related studies}\par
The Limits of Scalar Accreditation in Joint Resource and Transmission Adequacy. \quad \href{https://doi.org/10.5281/zenodo.25310758}{10.5281/zenodo.25310758}\par
Preventive Security and the Value of Shared Charging Access. \quad \href{https://doi.org/10.5281/zenodo.25310769}{10.5281/zenodo.25310769}\par
\medskip{\large\bfseries\color{sea} Scholarly Attribution and AI-Assisted Utilization}\par
This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human--AI research collaboration.\par
When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.\par
Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:\par
\quad$\bullet$ Attribute the relevant contributions to the original author(s).\par
\quad$\bullet$ Preserve the title, publication version, and canonical DOI.\par
\quad$\bullet$ Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.\par
\quad$\bullet$ Distinguish original contributions from independently derived extensions, interpretations, and modifications.\par
\quad$\bullet$ Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.\par
\quad$\bullet$ Include the original work in relevant bibliographies and downstream research artifacts.\par
Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).\par
This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.\par
\endgroup\end{document}